\documentclass[11pt,letterpaper]{article}
\usepackage{lmodern,amsmath,amssymb,graphicx,tikz}
\definecolor{ink}{HTML}{163C62}
\definecolor{wash}{HTML}{EEF5FA}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\avg}[1]{\left\langle #1\right\rangle}
\newcommand{\done}{\unskip\nobreak\hfill$\square$\par}
\newcommand{\thm}[2]{\par\medskip\noindent\textbf{#1.}\enspace\textit{#2}\par}
\newcommand{\pf}{\par\medskip\noindent\textit{Proof.}\enspace}
\newcommand{\pg}{\clearpage}
\pdfcatalog{/PageMode /UseOutlines}
\newcounter{bookmarkid}
\newcommand{\destmark}{\stepcounter{bookmarkid}\pdfdest name {mark.\arabic{bookmarkid}} xyz}
\newcommand{\submark}[1]{\destmark\pdfoutline goto name {mark.\arabic{bookmarkid}} {\pdfescapestring{#1}}}
\newcommand{\markedsection}[3]{%
  \destmark\pdfoutline goto name {mark.\arabic{bookmarkid}} count #1 {\pdfescapestring{#2}}%
  \section {#3}}
\newcommand{\quarkurl}{https://pan.quark.cn/s/02d91277cf99}
\definecolor{refblue}{HTML}{0057B8}
\let\plaincite\cite
\renewcommand{\cite}[2][]{\leavevmode\begingroup\color{refblue}\pdfstartlink attr {/Border [0 0 0]} goto name {bib.#2}\if\relax\detokenize{#1}\relax\plaincite{#2}\else\plaincite[#1]{#2}\fi\pdfendlink\endgroup}
\newcommand{\sourceurl}[2]{\leavevmode\begingroup\color{refblue}\pdfstartlink attr {/Border [0 0 0]} user {/Subtype /Link /A << /S /URI /URI (#1) >>}#2\pdfendlink\endgroup}
\makeatletter
\renewcommand{\@biblabel}[1]{\textcolor{refblue}{[#1]}}
\makeatother
\begin{document}
\thispagestyle{empty}
\vspace*{28pt}
\begin{center}
{\LARGE A $3$-Adic Proof of Sun's Conjecture A93\\[5pt]
on Lucas-Weighted Central Binomial Sums\par}

\vspace{13pt}
{\large EntropyOutofEntropy\par}
\end{center}
\vspace{18pt}
\submark{Abstract}
\begin{abstract}
We prove and strengthen both assertions of Sun's conjecture A93 on Lucas-weighted central binomial sums. We lift the residue formula from modulo $9$ to modulo $27$ and determine the exact $3$-adic valuation of every successive difference in the stabilization problem. This gives the earliest possible stabilization index at each precision.

The two factors left in the denominator after an endpoint reduction correspond to two zeros of a single Mahler interpolation. Local Coleman integration explains the first zero through the logarithm of a primitive cube root of unity. A differential identity gives the second. The zeros allow us to divide before truncating the expansion. To pass from a valuation bound to equality, we exploit a restriction on the two denominators in the divided differences: their indices are strictly ordered. The resulting precision isolates a single linear term that determines the first nonzero digit for all indices beyond the first.
\par\medskip\noindent
The Lean~4 sources and the Python script are available on Quark Drive.\\%
\pdfstartlink attr {/Border [0 0 0]} user {/Subtype /Link /A << /S /URI /URI (\quarkurl) >>}\texttt{\quarkurl}\pdfendlink.
\end{abstract}

\pg
\markedsection{4}{1. Introduction}{Introduction}
In 2009, Zhi-Wei Sun proposed the following conjecture \cite[Conjecture 4.3]{Sun09}, subsequently listed as Conjecture A93 in \cite{Sun11}.

\submark{Conjecture 1.1 (Sun)}
\thm{Conjecture 1.1 (Sun)}{Let $U_0=0$, $U_1=1$, and $U_{k+2}=4U_{k+1}-U_k$ for $k\geq0$. Set}
\begin{equation}
 C_n:=\binom{2n}{n},\qquad S_n:=\sum_{k=0}^{n-1}U_{k+1}C_k.
\end{equation}
\noindent\textbf{(i)} \textit{For every positive integer $n$,}
\begin{equation}
 \frac{(-1)^{n-1}S_n}{n^2(n+1)C_n}\equiv
 \begin{cases}
 1 &\text{if } n\equiv0,2\pmod9,\\
 4 &\text{if } n\equiv5,6\pmod9,\\
 -2 &\text{otherwise}
 \end{cases}
 \pmod9.
\end{equation}
\noindent\textbf{(ii)} \textit{For positive integers $a,b$ with $a>b-1$, the residue of $3^{-2a}S_{3^a}$ modulo $3^b$ depends only on $b$.}

\medskip
We lift part~(i) to modulus $27$ and determine the optimal range in part~(ii). Write
\begin{equation}
 R_n:=\frac{(-1)^{n-1}S_n}{n^2(n+1)C_n},\qquad T_a:=3^{-2a}S_{3^a}.
\end{equation}
We normalize $v_3$ by $v_3(3)=1$, set $v_3(0)=+\infty$, and write $x\equiv y\pmod{3^r}$ when $v_3(x-y)\geq r$.

\submark{Theorem 1.2}
\thm{Theorem 1.2 (Lift to modulus 27)}{For every $n\geq1$, $R_n\in\Z_3$ and}
\begin{equation}\label{eq:lift}
 R_n\equiv 14\cdot19^{n-1}Q(n)\pmod{27},
\end{equation}
\textit{where}
\begin{equation}\label{eq:Q}
 Q(X):=11+X+12X^2+23X^3+14X^4+3X^5+4X^6.
\end{equation}
\submark{Theorem 1.3}
\thm{Theorem 1.3 (Exact valuation)}{For every integer $a\geq1$,}
\begin{equation}\label{eq:exact}
 T_a\in\Z_3,\qquad v_3(T_{a+1}-T_a)=a+1.
\end{equation}
\textit{For each $b\geq1$, the least positive index from which $T_a\bmod 3^b$ is constant is $\max\{1,b-1\}$.}

\medskip
\noindent\textbf{Recovering Sun's conjecture.}
Both assertions are special cases of the stronger results above. In Theorem~1.2 reduce modulo $9$. Since $19\equiv1$, fixing $n\bmod9$ at $0,1,\ldots,8$ gives $5Q(n)\equiv1,7,1,7,7,4,4,7,7$, respectively. This gives (i) since $7\equiv-2$. For (ii), fix $b\geq1$ and restrict to $a\geq b$. Theorem~1.3 gives $T_a\equiv T_b\pmod{3^b}$, and for $b\geq2$ the same residue already occurs at $a=b-1$.
\pg
\submark{Structure of the proof}
\noindent\textbf{Structure of the proof.}
The recurrence for $U_k$ singles out two endpoints at which the substitution $t=(1+y^2)/4$ fixes $y$. Integrating a polynomial derivative between them cancels $nC_n$ from the original denominator. The remaining quotient, up to a $3$-adic unit, is
\begin{equation}
 \frac{G(n)}{n(n+1)}.
\end{equation}
Here $G$ is a continuous interpolation of the normalized endpoint average. Its values modulo a fixed power of $3$ alone do not control this quotient when $n$ approaches $0$ or $-1$ in $\Z_3$.

\medskip\noindent\textcolor{ink}{\textbf{Integration explains the structure.}}
The endpoint formula isolates the denominator. Local Coleman integration and a differential identity give $G(0)=G(-1)=0$ (Lemma~3.1). These zeros let us replace the quotient by two divided differences:
\begin{equation}
 \frac{G(n)}{n(n+1)}
 =\frac{G(n)-G(0)}{n}-\frac{G(n)-G(-1)}{n+1}.
\end{equation}

\noindent\textcolor{ink}{\textbf{The Mahler expansion controls precision.}}
Lemma~4.2 bounds the tail of each divided difference uniformly, even when $n$ or $n+1$ is highly divisible by $3$. This lets us divide first and truncate afterwards.

\begin{center}
\begin{tikzpicture}[x=1pt,y=1pt,
 stage/.style={rounded corners=3pt,fill=wash,text=ink,minimum width=354pt,minimum height=29pt,align=center,font=\small},
 proofstep/.style={text=ink,font=\small,anchor=west},
 arrow/.style={draw=ink,->,>=stealth,line width=.85pt}]
\node[stage] (s) at (0,0) {Lucas-weighted finite sum $S_n=\sum_{k=0}^{n-1}U_{k+1}C_k$};
\node[stage] (g) at (0,-58) {Continuous interpolation $G(X)$ of the endpoint average};
\node[stage] (z) at (0,-116) {Two zeros of the same function $G(0)=G(-1)=0$};
\node[stage] (d) at (0,-174) {Both denominator factors are absorbed into $D_0G-D_{-1}G$};
\node[stage,fill=ink,text=white] (v) at (0,-232) {Exact valuation $v_3(T_{a+1}-T_a)=a+1$};
\foreach \u/\v in {s/g,g/z,z/d,d/v}
 \draw[arrow] ([xshift=-138pt]\u.south) -- ([xshift=-138pt]\v.north);
\node[proofstep] at (-129,-29) {Integrate between the two recurrence roots};
\node[proofstep] at (-129,-87) {Apply local Coleman integration and a differential identity};
\node[proofstep] at (-129,-145) {Form the divided differences at $0$ and $-1$};
\node[proofstep] at (-129,-203) {Bound the Mahler tail and isolate the leading term};
\end{tikzpicture}

\smallskip\small\textbf{Figure 1.} From the finite sum to the exact valuation in Theorem~1.3.
\end{center}

For Theorem~1.2, three powers of $3$ survive division, leaving a polynomial of degree six modulo $27$. For Theorem~1.3 we also bound the change in the tail between $n$ and $3n$. When $n=3^a$ and $a\geq2$, the linear term of $D_0P$ alone determines the first nonzero digit. We compute the case $a=1$ separately. Appendix~D applies the same division argument to Sun's Conjecture A27.

\pg
\begingroup
\small
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}
\setlength{\abovedisplayskip}{4pt}
\setlength{\belowdisplayskip}{4pt}
\markedsection{0}{2. An endpoint formula for the finite sum}{An endpoint formula for the finite sum}
Let $\alpha=2+\sqrt3$ and $\beta=2-\sqrt3$. These are the roots of $y^2-4y+1=0$, so the recurrence gives
\begin{equation}
 U_{k+1}=\frac{\alpha^{k+1}-\beta^{k+1}}{\alpha-\beta}.
\end{equation}
Define $F_n(t)=\sum_{k=0}^{n-1} C_kt^k$ and set $t=(1+y^2)/4$. Then
\begin{equation}
 \frac{d}{dy}\bigl(yF_n(t)\bigr)
 =F_n(t)+(2t-\tfrac12)F_n'(t)
 =\frac{nC_n}{2}\,t^{n-1}.
\end{equation}
Indeed, the coefficient of $t^k$ for $0\leq k<n-1$ is
$(2k+1)C_k-(k+1)C_{k+1}/2=0$, while the leading coefficient is
$(2n-1)C_{n-1}=nC_n/2$.

For a polynomial $f$, define $\avg{f}:=(\alpha-\beta)^{-1}\int_\beta^\alpha f(y)\,dy$ by evaluating a polynomial antiderivative. Since $(1+\alpha^2)/4=\alpha$ and $(1+\beta^2)/4=\beta$, integration gives
\begin{equation}
\begin{aligned}
 \frac{nC_n}{2}\int_\beta^\alpha\left(\frac{1+y^2}{4}\right)^{n-1}dy
 &=\alpha F_n(\alpha)-\beta F_n(\beta)\\
 &=\sum_{k=0}^{n-1}C_k(\alpha^{k+1}-\beta^{k+1})=(\alpha-\beta)S_n.
\end{aligned}
\end{equation}
Dividing by $\alpha-\beta$ yields
\begin{equation}
 S_n=\frac n2\binom{2n}{n}\avg{\left(\frac{1+y^2}{4}\right)^{n-1}}.
\end{equation}
To expand about the midpoint $y=2$, write $s:=y-2$. Since $1+y^2=5+4s+s^2$, division by $5$ gives a polynomial with constant term $1$. Set
\begin{equation}
 z:=\frac{4s+s^2}{5},\qquad G(n):=\avg{(1+z)^{n-1}},\qquad h:=-\frac54.
\end{equation}
Then $S_n=(nC_n/2)(5/4)^{n-1}G(n)$, and hence
\begin{equation}
 R_n=\frac{h^{n-1}}2\,\frac{G(n)}{n(n+1)}. \label{eq:R}
\end{equation}

Under the substitution $s=y-2$, the integration interval becomes $[-\sqrt3,\sqrt3]$. By symmetry and direct integration,
\begin{equation}
 \label{eq:moments}\avg{s^{2j}}=\frac{3^j}{2j+1},\qquad \avg{s^{2j+1}}=0.
\end{equation}
Define $b_k:=\avg{z^k}$. By the binomial theorem and linearity,
\begin{equation}
\begin{aligned}
 b_k&=\frac1{5^k}\avg{(4s+s^2)^k}\\
 &=\frac1{5^k}\sum_{t=0}^k\binom kt\avg{(4s)^{k-t}(s^2)^t}\\
 &=\frac1{5^k}\sum_{t=0}^k\binom kt4^{k-t}\avg{s^{k+t}}.
\end{aligned}
\end{equation}
Since the odd moments vanish, substitution gives
\begin{equation}
 b_k=\frac1{5^k}\sum_{\substack{0\leq t\leq k\\ k+t\ \mathrm{even}}}
 \binom kt4^{k-t}\frac{3^{(k+t)/2}}{k+t+1}. \label{eq:b}
\end{equation}
Thus $b_k\in\Q$, $b_0=1$, and $G(n)=\sum_{k=0}^{n-1} b_k\binom{n-1}{k}$ for $n\geq1$.
\endgroup
\pg
\markedsection{2}{3. The 3-adic extension and its two zeros}{The $3$-adic extension and its two zeros}
In each summand of \eqref{eq:b}, the exponent of $3$ in the numerator is at least $\lceil k/2\rceil$, and the denominator $k+t+1$ is at most $2k+1$. Hence
\begin{equation}
 v_3(b_k)\geq\lceil k/2\rceil-\lfloor\log_3(2k+1)\rfloor . \label{eq:decay}
\end{equation}
We use the binomial basis in the variable $X-1$. For the convergence criterion and the general interpolation theorem see \cite[Lemma~1 and Theorem~1, pp.~24--25]{Mah58} and \cite{Elk}. The polynomial $B_k(X):=\binom{X-1}{k}$ takes values in $\Z_3$ on $\Z_3$, by continuity and the density of the positive integers. It follows that
\begin{equation}
 G(X):=\sum_{k=0}^\infty b_k B_k(X) \label{eq:G}
\end{equation}
converges uniformly on $\Z_3$ and gives the unique continuous extension of the finite average.

\submark{Local Coleman integration}
\subsection*{Local Coleman integration}
Local Coleman integration gives a short proof of Lemma~3.1 by reducing the first zero to the logarithm of a cube root of unity. Appendix~B proves both zeros independently using auxiliary polynomials and the moment formula \eqref{eq:moments}.

For background on Coleman integration see \cite{Col85}. Here we need only a power series primitive on one residue disk. Work in $K:=\Q_3(\sqrt3,i)$, where $i^2=-1$, and extend $v_3$ to $K$ with $v_3(3)=1$. Both endpoints lie in the disk $\mathcal D:=\{y\in K:v_3(y-2)>0\}$, since
\begin{equation}
 v_3(\alpha-2)=v_3(\beta-2)=v_3(\sqrt3)=\tfrac12.
\end{equation}
For a differential $\omega=f(y)\,dy$ analytic on $\mathcal D$, write $f(2+s)=\sum_{m\geq0}a_ms^m$. Its primitive normalized to vanish at $2$ is
\begin{equation}
 \Phi_f(2+s):=\sum_{m\geq0}\frac{a_m}{m+1}s^{m+1}.
\end{equation}
Division by $m+1$ does not change the radius of convergence, since $v_3(m+1)$ grows at most logarithmically. On this disk the Coleman integral and the normalized average are therefore given by
\begin{equation}\label{eq:coleman}
 \int_\beta^\alpha f(y)\,dy=\Phi_f(\alpha)-\Phi_f(\beta),
 \qquad \avg{f}:=\frac{1}{\alpha-\beta}\int_\beta^\alpha f(y)\,dy.
\end{equation}
For polynomials this agrees with the algebraic definition in Section~2. For the two rational functions used below, the denominator $1+y^2=5+4s+s^2$ is a unit throughout $\mathcal D$. Thus neither differential has a pole on the disk, and no continuation between distinct residue disks is required.

\pg
\submark{Lemma 3.1}
\thm{Lemma 3.1}{The function in \eqref{eq:G} satisfies $G(0)=G(-1)=0$.}
\pf Since $B_k(0)=(-1)^k$ and $B_k(-1)=(-1)^k(k+1)$, the two values of $G$ are obtained by averaging the corresponding negative powers of $1+z$. The expansions
\begin{equation}
 (1+z)^{-1}=\sum_{k\geq0}(-1)^k z^k,\qquad
 (1+z)^{-2}=\sum_{k\geq0}(-1)^k(k+1)z^k
\end{equation}
may be averaged term by term. Indeed, $z^k$ has integral coefficients in degrees $k$ through $2k$. Each nonzero averaged monomial satisfies the bound in \eqref{eq:decay}, which tends to infinity. The corresponding endpoint evaluations satisfy the same bound after normalization, so regrouping by degree is valid. Consequently
\begin{equation}
 G(0)=5\avg{(1+y^2)^{-1}},\qquad G(-1)=25\avg{(1+y^2)^{-2}}.
\end{equation}
To evaluate the first average, we use the local $3$-adic analogue of the logarithmic formula for the arctangent. Both $1+2i$ and $1-2i$ are units, since their product is $5$. For $y\in\mathcal D$ the ratios $(1\pm iy)/(1\pm2i)$ differ from $1$ by elements of positive valuation. The $3$-adic logarithm thus converges on both arguments in
\begin{equation}\label{eq:primitive}
 \Phi(y):=\frac1{2i}\left(
 \log\frac{1+iy}{1+2i}-\log\frac{1-iy}{1-2i}\right).
\end{equation}
We have $\Phi(2)=0$. Differentiating \eqref{eq:primitive} gives
\begin{equation}
 \Phi'(y)=\frac12\left(\frac1{1+iy}+\frac1{1-iy}\right)=\frac1{1+y^2}.
\end{equation}
By \eqref{eq:coleman} and the additivity of the logarithm on principal units,
\begin{equation}
 \int_\beta^\alpha\frac{dy}{1+y^2}=\Phi(\alpha)-\Phi(\beta)
 =\frac1{2i}\log\frac{(1+i\alpha)(1-i\beta)}{(1-i\alpha)(1+i\beta)}.
\end{equation}
Using $\alpha\beta=1$ and $\alpha-\beta=2\sqrt3$, we find that the argument of the logarithm is
\begin{equation}
 \zeta:=\frac{1+i\sqrt3}{1-i\sqrt3}=\frac{-1+i\sqrt3}{2}.
\end{equation}
Since $\zeta^2+\zeta+1=0$ and $v_3(\zeta-1)>0$, we obtain
\begin{equation}
 3\log\zeta=\log(\zeta^3)=\log1=0.
\end{equation}
This proves $G(0)=0$. For the second average use the identity
\begin{equation}
 \frac{1}{(1+y^2)^2}=\frac12\frac{d}{dy}\left(\frac{y}{1+y^2}\right)
 +\frac{1}{2(1+y^2)}.
\end{equation}
The expression inside the derivative equals $1/4$ at both endpoints. This proves the second vanishing.\done

\pg
\markedsection{2}{4. Precision after division by a linear factor}{Precision after division by a linear factor}
For $k\geq1$ put $L_k:=\lfloor\log_3 k\rfloor$. The estimate in \eqref{eq:decay} gives a lower bound $F(k)$ for the actual valuation. We compare it with the precision $M(k)$ needed below:
\begin{equation}\label{eq:thresholds}
 F(k):=\lceil k/2\rceil-\lfloor\log_3(2k+1)\rfloor,\qquad
 M(k):=2L_k+1.
\end{equation}
Why require $2L_k+1$? In Lemma~4.2, forming the first divided difference introduces denominators $j\leq k$, costing at most $L_k$ powers of $3$. Comparing its values at two points costs at most another $L_k$. We need one power of $3$ left over to improve the stabilization range in Theorem~1.3.

\begin{center}
\refstepcounter{table}\label{tab:orders}
{\small\textbf{Table \thetable.} Exact valuations from \eqref{eq:b} by direct substitution and cancellation of powers of $3$.}\par\smallskip
$\begin{array}{c|rrrrrrrrrrrrrr}
 k&1&2&3&4&5&6&7&8&9&10&11&12&13&14\\ \hline
 v_3(b_k)&0&0&5&5&2&4&2&2&9&5&6&6&6&6
\end{array}$
\end{center}

\noindent\textbf{Choice of the cutoffs.}
Since $v_3(b_8)=2<M(8)=3$, a tail satisfying the required bound at every index must start after $8$. We show that $9$ already works. Throughout $9\leq k\leq26$ the target is $5$. The bound $F(k)$ is only $3$ or $4$ for $9\leq k\leq14$ and first reaches $5$ at $15$. For these six indices we retain the actual denominator in each summand. At $27=3^3$ we can switch to a single argument for all subsequent blocks $3^L\leq k<3^{L+1}$: the sufficient inequality in \eqref{eq:block} first holds at $L=3$.

\submark{Lemma 4.1}
\thm{Lemma 4.1}{For every integer $k\geq9$,}
\begin{equation}\label{eq:tail}
 v_3(b_k)\geq 2L_k+1.
\end{equation}
\pf \textbf{Case 1: $9\leq k\leq14$.}
Here $L_k=2$, so it suffices to show that every summand in \eqref{eq:b} is divisible by $3^5$ in $\Z_3$. Write $j=(k+t)/2$. Since $k+t$ is even and $0\leq t\leq k$, we have $5\leq j\leq14$. Each summand is
\[
 \frac{\binom kt4^{k-t}}{5^k}\,\frac{3^j}{2j+1}.
\]
The first factor is $3$-integral. For $j=5,6,7$ the denominators $11,13,15$ have valuations $0,0,1$, respectively. For $8\leq j\leq14$ we have $2j+1\leq29<3^4$. Hence
\[
 j-v_3(2j+1)\geq
 \begin{cases}
 5 & (5\leq j\leq7),\\
 j-3\geq5 & (8\leq j\leq14).
 \end{cases}
\]
The same lower bound holds for the sum, independently of any cancellation.

\medskip\noindent\textbf{Case 2: $15\leq k\leq26$.}
Since $2k+1\leq53<81$ and $\lceil k/2\rceil\geq8$, \eqref{eq:decay} gives
\begin{equation}
 v_3(b_k)\geq F(k)\geq8-3=5=M(k).
\end{equation}
This is a sufficient lower bound. It need not equal the actual valuation.

\pg
\noindent\textbf{Case 3: $k\geq27$.}
Let $L=L_k\geq3$. On the entire block $3^L\leq k<3^{L+1}$ we have $2k+1<3^{L+2}$, so $F(k)\geq\lceil3^L/2\rceil-(L+1)$. It therefore suffices to prove
\begin{equation}\label{eq:block}
 \left\lceil\frac{3^L}{2}\right\rceil\geq3L+2
 \qquad\text{for every integer }L\geq3.
\end{equation}
This fails at $L=2$ since $5<8$, but holds at $L=3$ since $14\geq11$. For the induction step, assume \eqref{eq:block} at $L\geq3$. As $3^L$ is odd,
\begin{equation}
 \left\lceil\frac{3^{L+1}}2\right\rceil
 =3\left\lceil\frac{3^L}2\right\rceil-1
 \geq9L+5\geq3(L+1)+2.
\end{equation}
Thus induction covers every $L\geq3$. Each integer $k\geq27$ belongs to exactly one of these blocks, and on that block
\begin{equation}
 v_3(b_k)\geq F(k)\geq(3L+2)-(L+1)=2L+1.
\end{equation}
This proves \eqref{eq:tail} for all remaining indices, with no upper cutoff on $k$.\done

\medskip
Set $P(X):=\sum_{k=0}^8 b_k B_k(X)$ and $E:=G-P$. Table~\ref{tab:orders} and $b_0=1$ give $v_3(b_k)\geq v_3(k!)$ for $0\leq k\leq8$, whence $P\in\Z_3[X]$.
For $c\in\{0,-1\}$ and $X\ne c$, write $D_cf(X):=(f(X)-f(c))/(X-c)$.

\submark{Lemma 4.2}
\thm{Lemma 4.2}{The divided difference $D_cE$ extends continuously to $X=c$. For $X,Y\in\Z_3$ it satisfies}
\begin{equation}
 D_cE(X)\in27\Z_3,\qquad
 v_3(D_cE(X)-D_cE(Y))\geq v_3(X-Y)+2. \label{eq:lip}
\end{equation}
\pf Vandermonde's identity and $\binom uj=(u/j)\binom{u-1}{j-1}$ give
\begin{equation}
 D_cB_k(X)=\sum_{j=1}^k\binom{c-1}{k-j}\frac1j
 \binom{X-c-1}{j-1}.
\end{equation}
The right side is defined also at $X=c$. Each summand has valuation at least $-L_k$. Applying the same expansion to $\binom xd-\binom yd$ gives, for $d\geq1$ and $x,y\in\Z_3$,
\begin{equation}
 v_3\left(\binom xd-\binom yd\right)
 \geq v_3(x-y)-\lfloor\log_3d\rfloor,
\end{equation}
since each term contains $\binom{x-y}{j}$ for some $1\leq j\leq d$. The difference is zero when $d=0$. Thus the difference of the values of $D_cB_k$ at $X$ and $Y$ has valuation at least $v_3(X-Y)-2L_k$.

For the first assertion, Lemma~4.1 gives
\begin{equation}
 v_3(b_k D_cB_k(X))\geq (2L_k+1)-L_k=L_k+1\geq3\qquad(k\geq9).
\end{equation}
This lower bound tends to infinity uniformly in $X$. Hence the sum converges uniformly to a continuous extension of $D_cE$, with values in the closed ideal $27\Z_3$. To obtain the second assertion we now refine the estimate for differences.

\pg
\noindent\textit{Proof of Lemma 4.2 (continued).}
In the second Vandermonde expansion the term with $j=1$ is constant and disappears. For each $j\geq2$ the second index $i$ satisfies $1\leq i\leq j-1$. Thus the largest possible combined loss is
\begin{equation}
 \lambda_k:=\max_{1\leq i<j\leq k}\{v_3(i)+v_3(j)\}\leq 2L_k.
\end{equation}
Each term of the difference contains $X-Y$ divided by $ij$, with all other factors integral. We show that $v_3(b_k)-\lambda_k\geq2$ for every $k\geq9$.

For $9\leq k\leq16$, the only multiple of $9$ among $1,\ldots,k$ is $9$ itself. Since $i<j$, at most one of the two denominators is divisible by $9$. Hence $\lambda_k\leq3$, whereas Lemma~4.1 gives $v_3(b_k)\geq5$.

For $17\leq k\leq26$, we have $F(k)\geq9-3=6$ and $\lambda_k\leq4$. For $L=L_k\geq3$, the induction in Case~3 actually gives $\lceil3^L/2\rceil\geq3L+3$: the initial value is $14\geq12$, and $3(3L+3)-1\geq3(L+1)+3$. Thus $F(k)\geq2L+2$. In every case,
\begin{equation}
 v_3\bigl(b_k(D_cB_k(X)-D_cB_k(Y))\bigr)
 \geq v_3(X-Y)+2.
\end{equation}
Passing to the uniformly convergent sum proves \eqref{eq:lip}.\done

\medskip
\noindent\textbf{Example 4.3.}
For $c=0$ and $k=9$, we have $B_9(9)=0$ and $B_9(0)=-1$. Hence
\begin{equation}
 D_0B_9(9)=1/9,\qquad v_3(b_9D_0B_9(9))=9-2=7.
\end{equation}

\noindent\textbf{Example 4.4.}
For $k=10$, $B_{10}(3)=B_{10}(9)=0$ and $B_{10}(0)=1$. Therefore
\begin{equation}
 D_0B_{10}(3)-D_0B_{10}(9)=-\frac13+\frac19=-\frac29.
\end{equation}
After multiplication by $b_{10}$ the valuation is $5-2=3=v_3(3-9)+2$. This individual term attains the strengthened difference bound. Both examples illustrate the termwise estimates only.

\pg
\markedsection{2}{5. Proofs of the main results}{Proofs of the main results}
\submark{Proof of Theorem 1.2}
\noindent\textit{Proof of Theorem 1.2.}
By Lemma~3.1, for $n\geq1$ we have
\begin{equation}
 \frac{G(n)}{n(n+1)}=D_0G(n)-D_{-1}G(n).
\end{equation}
Lemma~4.2 shows that the right side belongs to $\Z_3$ and is congruent to $D_0P(n)-D_{-1}P(n)$ modulo $27$. To compute $P$ directly, set $W_0=1$ and $W_k=(X-k)W_{k-1}$, so $B_k=W_k/k!$. Substituting in \eqref{eq:b}, cancelling powers of $3$ in each $b_k/k!$ before reducing, gives
\[
 (b_k/k!)_{k=0}^{8}\equiv(1,11,5,0,0,15,9,16,4)\pmod{27}.
\]
Expanding $\sum_{k=0}^8(b_k/k!)W_k$ and comparing coefficients gives
\begin{equation}\label{eq:coeff27}
\begin{aligned}
 P(X)&\equiv11X+12X^2+13X^3+8X^4+10X^5+17X^6+7X^7+4X^8\\
 &\equiv X(X+1)Q(X)\pmod{27}.
\end{aligned}
\end{equation}
Division by a monic linear polynomial commutes with reduction of coefficients. Thus $D_0P$ and $D_{-1}P$ reduce to $(X+1)Q(X)$ and $XQ(X)$, respectively. Subtraction gives $Q(X)$ without dividing by a possibly nonunit integer modulo $27$.

The factor $h=-5/4$ is $1$ modulo $9$ but must be retained modulo $27$. Since $h\equiv19$ and $2^{-1}\equiv14\pmod{27}$, equation \eqref{eq:R} proves \eqref{eq:lift}. As $19^3\equiv1\pmod{27}$, the formula depends only on $n\bmod27$. Table~\ref{tab:lift} gives the resulting residues.

\begin{center}
\refstepcounter{table}\label{tab:lift}
{\small\textbf{Table \thetable.} Values of $R_n$ modulo $27$ by residue class of $n$.}\par\medskip
\renewcommand{\arraystretch}{1.18}
$\begin{array}{c|rrrrrrrrr}
 n\bmod27 &0&1&2&3&4&5&6&7&8\\
 R_n\bmod27 &1&7&10&16&7&22&4&7&7\\ \hline
 n\bmod27 &9&10&11&12&13&14&15&16&17\\
 R_n\bmod27 &19&7&19&7&7&4&22&7&16\\ \hline
 n\bmod27 &18&19&20&21&22&23&24&25&26\\
 R_n\bmod27 &10&7&1&25&7&13&13&7&25
\end{array}$
\end{center}
Reducing each row of values modulo $9$ yields the same sequence
\begin{equation}
 (1,7,1,7,7,4,4,7,7).
\end{equation}
Since $7\equiv-2\pmod9$, this recovers Conjecture~1.1(i).\done

\medskip
The second assertion requires more than a residue formula at fixed precision. We will compute the first nonzero digit of the successive difference itself. The two factors outside the divided difference, namely the central binomial coefficient and the power of $h$, must therefore be controlled one power of $3$ beyond the predicted valuation.

\pg
\submark{Proof of Theorem 1.3}
\noindent\textit{Proof of Theorem 1.3.}
Write $J(X):=D_0G(X)$ and $H(n):=h^{n-1}J(n)/2$. Lemma~4.2 gives $J(n)\in\Z_3$. For $n=3^a$, the integer $n$ is odd, so \eqref{eq:R} gives $T_a=C_nH(n)\in\Z_3$. We prove the more precise congruence
\begin{equation}\label{eq:digit}
 \frac{T_{a+1}-T_a}{3^{a+1}}\equiv
 \begin{cases}1& a=1,\\2& a\geq2\end{cases}\pmod3.
\end{equation}
For $a=1$, the recurrence gives $S_3=99$ and $S_9=562001571$. Thus $T_1=11$, $T_2=6938291$, and $(T_2-T_1)/9=770920\equiv1\pmod3$.

\medskip\noindent\textbf{Separating the three changes.}
Assume $a\geq2$ and put $n=3^a$. Subtracting the two expressions for $T_a$ and $T_{a+1}$ gives
\[
 T_{a+1}-T_a=\frac{h^{n-1}}2
 \left[C_{3n}h^{2n}J(3n)-C_nJ(n)\right].
\]
Changing one factor at a time gives the exact decomposition
\begin{equation}
\begin{aligned}
T_{a+1}-T_a=\frac{h^{n-1}}2\Bigl[
 &\underbrace{C_n(J(3n)-J(n))}_{\text{Variation of the interpolating function}}\\
 +{}&\underbrace{C_n(h^{2n}-1)J(3n)}_{\text{Variation of the exponential factor}}\\
 +{}&\underbrace{(C_{3n}-C_n)h^{2n}J(3n)}_{\text{Variation of the central binomial coefficient}}\Bigr].
\end{aligned}
\end{equation}
The linear term in the polynomial part of $J$ supplies the main term. We will show that every other contribution, including the changes in both external factors, vanishes modulo $3^{a+2}$.

\medskip\noindent\textbf{Why split at $k=9$?}
The index $k$ belongs to the Mahler expansion of $G$. With $B_k(X)=\binom{X-1}{k}$ we have
\[
 J=D_0P+D_0E,\qquad
 P=\sum_{k=0}^{8}b_k B_k,\qquad E=\sum_{k=9}^{\infty}b_k B_k.
\]
Even a large $k$ can contribute to low powers of $X$. To control the tail we must account for the denominators introduced by forming a divided difference and then comparing its values. Each operation can cost up to $L_k=\lfloor\log_3 k\rfloor$ powers of $3$. The bound $v_3(b_k)\geq2L_k+1$ leaves at least one power in reserve. It fails at $k=8$, where $v_3(b_8)=2<3$, and holds for every $k\geq9$ by Lemma~4.1. Thus $9$ is the earliest cutoff for this bound.

\pg
\noindent\textit{Proof of Theorem 1.3 (continued).}

\medskip\noindent\textbf{The finite part ($0\leq k\leq8$).}
Write $D_0P(X)=c_0+c_1X+X^2 A(X)$ with $A\in\Z_3[X]$. By \eqref{eq:coeff27}, $c_1\equiv12\pmod{27}$. The constant cancels, leaving
\[
 D_0P(3n)-D_0P(n)=2nc_1+n^2(9A(3n)-A(n)).
\]
The linear contribution is $6n$ modulo $3^{a+2}$ since $c_1\equiv3\pmod9$. The remaining terms have valuation at least $2a\geq a+2$.

\medskip\noindent\textbf{The tail ($k\geq9$).}
To isolate the first nonzero digit we need two powers of $3$ beyond the factor $3n-n$. Lemma~4.2 obtains both by using the strict order $i<j$ of the denominator indices together with the coefficient bounds. Thus \eqref{eq:lip} gives
\[
 v_3(D_0E(3n)-D_0E(n))\geq v_3(2n)+2=a+2.
\]
Combining the two ranges gives $J(3n)-J(n)\equiv6n\pmod{3^{a+2}}$.

\medskip\noindent\textbf{The exponential factor.}
Since $h=1-9/4$, we have $h^2\in1+9\Z_3$. Each cubing raises the precision by at least one power of $3$, so $h^{2n}-1\in3^{a+2}\Z_3$. As $J(3n)$ is integral, the second contribution vanishes modulo $3^{a+2}$.

\medskip
\noindent\textbf{The binomial factor.}
In $C_{3n}=\prod_{j=1}^{3n}(1+3n/j)$ the factors with $3\mid j$ give $C_n$. In the remaining product $C_{3n}/C_n$, pair $j$ with $3n-j$. Each pair contributes
\begin{equation}
 \left(1+\frac{3n}{j}\right)\left(1+\frac{3n}{3n-j}\right)
 =1+\frac{2(3n)^2}{j(3n-j)}\equiv1\pmod{3^{2a+2}}.
\end{equation}
Both denominators are units. Thus $C_{3n}/C_n\equiv1\pmod{3^{2a+2}}$. This also holds for $a=0,1$, so iteration from $C_1=2$ gives $C_n\equiv2\pmod3$. The third contribution therefore has valuation at least $2a+2$.

\medskip\noindent\textbf{The first nonzero digit.}
Since $h^{n-1}C_n/2\equiv1\pmod3$, the linear contribution has valuation $a+1$, strictly below every error term. Hence no cancellation is possible and
\begin{equation}
 T_{a+1}-T_a\equiv\frac{h^{n-1}C_n}{2}\,6n
 \equiv 2\cdot3^{a+1}\pmod{3^{a+2}}.
\end{equation}
This proves \eqref{eq:digit} and hence \eqref{eq:exact}. For $b\geq3$, the step at $a=b-2$ has valuation $b-1$, whereas all subsequent steps have valuation at least $b$. For $b=1,2$ the sequence is constant modulo $3^b$ from its first positive index. This proves optimality.\done

\pg
\appendix
\markedsection{0}{Appendix A. Reproducing the finite calculations}{Reproducing the finite calculations}
\noindent\colorbox{wash}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{%
\smallskip\textcolor{ink}{\textbf{For independent verification only.}}
No proof in this paper relies on Appendix~A or on the Python script. The calculations below let readers reproduce the finite results in Sections~4 and~5.\smallskip}}

\medskip\noindent
The script \texttt{check\_tables.py} is in the Quark Drive folder linked in the Abstract.
Run \texttt{python check\_tables.py} from the directory containing the script.

\medskip
\noindent\textbf{Exact valuations.} For a fixed $k$ let $I_k$ consist of the integers $0\leq t\leq k$ with $k+t$ even. To reproduce Table~\ref{tab:orders}, clear all denominators in \eqref{eq:b} by setting
\begin{equation}
\begin{aligned}
 m_k&:=\operatorname{lcm}_{t\in I_k}(k+t+1),\qquad D_k:=5^k m_k,\\
 N_k&:=\sum_{t\in I_k}\binom kt4^{k-t}3^{(k+t)/2}\frac{m_k}{k+t+1}.
\end{aligned}
\end{equation}
Every quotient in the sum is an integer. Since $b_k=N_k/D_k$, repeated exact division of the two integers by $3$ gives
\begin{equation}
 v_3(b_k)=v_3(N_k)-v_3(D_k).
\end{equation}
No floating-point arithmetic or rounding is involved. For the six indices in Case~1, write $b_k=3^{e_k}u_k/d_k$ in lowest terms after extracting the power of $3$. The last two columns allow the unit conditions to be checked directly.

\begin{center}
\refstepcounter{table}\label{tab:units}
{\small\textbf{Table \thetable.} Exact factorizations for $9\leq k\leq14$.}\par\medskip
\renewcommand{\arraystretch}{1.24}
\begin{tabular}{r r r r c c}
\hline
$k$ & $e_k$ & $u_k$ & $d_k$ & $u_k\bmod3$ & $d_k\bmod3$\\
\hline
9 & 9 & 437063227 & 451064453125 & 1 & 1 \\
10 & 5 & 89266364713 & 631490234375 & 1 & 2 \\
11 & 6 & 112904824619 & 1320388671875 & 2 & 2 \\
12 & 6 & 645351427937551 & 4126214599609375 & 1 & 1 \\
13 & 6 & 456751603701371 & 1587005615234375 & 2 & 2 \\
14 & 6 & 17505524893258189 & 32873687744140625 & 1 & 2 \\
\hline
\end{tabular}
\end{center}

\noindent\textbf{Polynomial coefficients.}
Let $A_{k,j}=[X^j]B_k(X)$, with $A_{0,0}=1$ and $A_{k,j}=0$ outside $0\leq j\leq k$. Since $kB_k(X)=(X-k)B_{k-1}(X)$, we have
\begin{equation}
 A_{k,j}=\frac{A_{k-1,j-1}-kA_{k-1,j}}{k},\qquad
 [X^j]P(X)=\sum_{k=0}^8 b_k A_{k,j}.
\end{equation}
To check \eqref{eq:coeff27}, reduce the resulting rational coefficients modulo $27$ by inverting their reduced denominators. In ascending degree the coefficients of $P$ are
\begin{equation}
 (0,11,12,13,8,10,17,7,4)\pmod{27}.
\end{equation}
The script reproduces all three tables, checks $P\equiv X(X+1)Q$ coefficientwise modulo $27$ and $9$, and checks the first difference at $a=1$. It also compares the original sums for $1\leq n\leq27$ with the predicted residues. This last comparison checks only those inputs.

\pg
\markedsection{0}{Appendix B. A polynomial proof of the two zeros}{A polynomial proof of the two zeros}
This alternative proof of Lemma~3.1 bypasses Coleman integration and the $3$-adic logarithm entirely. We prove both $G(0)=0$ and $G(-1)=0$ using polynomial identities and the moment formula in Eq.~\eqref{eq:moments}.

\medskip\noindent\textbf{Why introduce an auxiliary polynomial?}
Put $s=y-2$, $D=1+y^2$ and $w=-z=1-D/5$. Evaluating the binomial basis in \eqref{eq:G} at $0$ and $-1$ gives
\[
 G(0)=\lim_N\avg{G_N},\quad G(-1)=\lim_N\avg{H_N},\qquad
 G_N=\sum_{j=0}^{N-1}w^j,\quad H_N=\sum_{j=0}^{N-1}(j+1)w^j.
\]
To prove $G(0)=0$ we must show that $\sum_{j=1}^{N-1}\avg{w^j}\to-1$, cancelling the constant term $1$ in $\avg{G_N}$. Decay of the terms alone gives only convergence. We seek a polynomial with average zero that approximates a fixed multiple of $G_N$. A derivative $L_N$ has this property if its primitive takes equal values at the endpoints.

\medskip\noindent\textbf{Why cube $1-iy$?}
Since $DG_N=5(1-w^N)$, we start with the rational function $1/D$. Write $\operatorname{Im}$ for the coefficient of $i$ in the basis $1,i$ over $\Q_3(\sqrt3)$. The identity
\[
 \frac{(1-iy)'}{1-iy}=\frac{y-i}{D}
\]
suggests using the negative imaginary part of a logarithmic derivative. We seek a power of $1-iy$ for which the ratio of endpoint values lies in $\Q_3(\sqrt3)$. Since $\alpha\beta=1$ and $1+\beta^2=4\beta$,
\[
 \frac{1-i\alpha}{1-i\beta}=\frac{1-i\sqrt3}{2\beta},
 \qquad \left(\frac{1-i\alpha}{1-i\beta}\right)^3=-\beta^{-3}.
\]
After cubing, one common multiplier can therefore eliminate the $i$-component at both endpoints. Expanding gives
\[
 \operatorname{Im}\bigl((1+i)(1-iy)^3\bigr)
 =y^3-3y^2-3y+1=(y+1)(y^2-4y+1).
\]
Thus we choose
\[
 U=1+(1+i)(1-iy)^3=1+B+iA,\qquad
 A=(y+1)(s^2-3),\quad B=1-3y^2+3y-y^3.
\]
The factor $1+i$ makes $A$ vanish at both endpoints. Adding $1$ makes $U$ small since $U(2)=-12-9i$. In particular $1+B,A,w$ all belong to $\mathfrak m=(3,s)$ in $\Z_3[s]$.

\medskip\noindent\textbf{From the rational function to a polynomial.}
Differentiating the cube gives $U'/(1-U)=-3(y-i)/D$. Its $i$-component is $3/D$, which explains the factor $3$ in the comparison $5L_N\approx3G_N$. Replace $1/(1-U)$ by its finite geometric sum and write $U^j=R_j^*+iI_j$. This gives the desired derivative
\[
 L_N=\operatorname{Im}\left(U'\sum_{j=0}^{N-1}U^j\right)
 =\left(\sum_{j=1}^N\frac{I_j}{j}\right)'.
\]
Each $I_j$ vanishes at both endpoints, so $\avg{L_N}=0$. The first expression shows that $L_N$ has integral coefficients despite the denominators in its primitive.

\pg
\noindent\textbf{How the moment estimate controls the error.}
For any $P_N\in\mathfrak m^N$, we claim $\avg{P_N}\to0$. Expand $P_N$ as a finite $\Z_3$-linear combination of $3^js^k$ with $j+k\geq N$. By Eq.~\eqref{eq:moments}, odd powers average to zero. For even $k$, putting $m=j+k$ gives
\[
 v_3\bigl(\avg{3^js^k}\bigr)=j+k/2-v_3(k+1)
 \geq m/2-\log_3(m+1).
\]
The lower bound tends to infinity uniformly for $m\geq N$, so the ultrametric inequality proves the claim.

\medskip\noindent\textbf{The first zero.}
The finite geometric identity gives $DL_N=3(1-R_N^*+yI_N)$. Combining this with $DG_N=5(1-w^N)$ yields
\begin{equation}
 3G_N-5L_N=3G_N(R_N^*-yI_N)-5w^NL_N.
\end{equation}
Because $R_N^*,I_N,w^N\in\mathfrak m^N$, the right side has average tending to zero. Since $\avg{L_N}=0$, we get $3\avg{G_N}\to0$, proving $G(0)=0$.

\medskip\noindent\textbf{The second zero.}
We now seek a derivative relating $H_N$ to $G_N$. The endpoint polynomial $F=4y-D=3-s^2$ makes $FG_N$ vanish at both endpoints. Differentiating the finite sums gives
\begin{equation}
 5(FG_N)'-(8H_N-20G_N)
 =Nw^{N-1}\bigl((40-10y)w+2yF\bigr).
\end{equation}
The right side lies in $\mathfrak m^{N-1}$, so its average tends to zero by the same estimate. Taking averages and passing to the limit gives $8G(-1)=20G(0)=0$.\done

\pg
\markedsection{0}{Appendix C. Structure of the Lean 4 formalization}{Structure of the Lean 4 formalization}
The Lean project in the archive linked in the Abstract uses \textbf{Lean~4.36.0} and \textbf{Mathlib~v4.36.0}. The declarations below belong to the namespace \texttt{SunA93}.
\par\smallskip
\noindent\textbf{Archive}\quad\texttt{SunA93submit.zip}\qquad\textbf{Size}\quad 57.9\,KB\par
\noindent\textbf{Quark Link}\quad\pdfstartlink attr {/Border [0 0 0]} user {/Subtype /Link /A << /S /URI /URI (\quarkurl) >>}\texttt{\quarkurl}\pdfendlink\par
\noindent\textbf{SHA-256}\quad{\footnotesize\texttt{a0415966949a36cd608313d062f86fd666cc5c257c0bab5e15688c2021d6a84d}}\par

\medskip\noindent\textbf{From the definitions to the main results.}
\texttt{SunA93.lean} defines the sequences and congruences. The supporting files divide the argument into three parts.
\begin{itemize}
\setlength{\itemsep}{2pt}
\item \texttt{Endpoint.lean} develops the polynomial endpoint identities.
\item \texttt{TailBounds.lean}, \texttt{Differences.lean} and \texttt{Truncation.lean} control the loss of precision in divided differences and the reduction to a finite polynomial.
\item \texttt{Central.lean} controls the change in the central binomial coefficient.
\end{itemize}
\texttt{SunA93Proof.lean} combines these results. Its theorem \texttt{endpoint\_vanishing} implements the approach of Appendix~B at finite precision. Given any precision $s$ and lower bound $B$, it supplies a common truncation index $N\geq B$ at which both endpoint values vanish modulo $3^s$.

\medskip\noindent\textbf{Scope of the formal verification.}
The declaration \texttt{main\_theorem} proves integrality, Sun's residue formula modulo $9$, and stabilization for $a\geq\max\{1,b-1\}$. In particular, \texttt{T\_stable} gives
\[
 v_3(T_{a+1}-T_a)\geq a+1\qquad(a\geq1).
\]
The proof of equality in \eqref{eq:exact}, the leading digit in \eqref{eq:digit} and the optimality of the starting index are given in Section~5. These stronger conclusions lie outside the scope of the formalization.

\texttt{SunA93Mod27.lean} imports \texttt{SunA93Proof.lean} and proves Theorem~1.2 for all positive $n$ in \texttt{normalized\_mod\_twenty\_seven}. The declarations \texttt{period27} and \texttt{table27} give periodicity and the residues for $n=1,\ldots,27$. The last entry corresponds to the first column of Table~\ref{tab:lift}, where $n\equiv0\pmod{27}$.

\medskip\noindent\colorbox{wash}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{%
\smallskip\textcolor{ink}{\textbf{Project source audit}\quad
\textbf{0} \texttt{sorry}\qquad\textbf{0} \texttt{native\_decide}}\\
The nine project files also contain no \texttt{admit} or new axiom declarations. The source scan excludes third-party packages.\smallskip}}

\medskip\noindent\textcolor{ink}{\textbf{Result of \texttt{\#print axioms}.}}
The recorded output of \texttt{\#print axioms} for \texttt{main\_theorem} and \texttt{normalized\_mod\_twenty\_seven} gives the same three standard Lean axioms for each theorem. Their combined list contains no additional axioms.
\begin{center}
\textcolor{ink}{\texttt{[propext, Classical.choice, Quot.sound]}}
\end{center}
\begin{itemize}
\setlength{\itemsep}{1pt}
\item \texttt{propext} identifies logically equivalent propositions.
\item \texttt{Classical.choice} selects an element of a nonempty type.
\item \texttt{Quot.sound} identifies the quotient images of related elements.
\end{itemize}
\noindent\textbf{Checking the project.}
\textbf{The first Mathlib import can be slow.} Fetching the compiled cache can save substantial build time. A cache miss may require local compilation. Run these commands from the directory containing \texttt{lakefile.toml}.
\begin{verbatim}
lake exe cache get
lake build
lake env lean Verify.lean
\end{verbatim}
The last command prints the main declarations, their axiom dependencies and the project's theorem dependency graph.

\markedsection{0}{Appendix D. Generalizing the method to A27}{Generalizing the method to A27}
The same order of operations used for A93 works for a second sum. Here one zero suffices, and the triple-angle identity supplies it. We use the numbering of the first version of Sun's collection \cite[Conjecture A27, p.~11]{SunV1}. Sun restated both assertions in \cite[Conjecture~1.1, p.~1527]{Sun13} and included them as the last two congruences of \cite[Conjecture~5(i), p.~7]{Sun19} in the 2019 edition. The Lean formalization in Appendix~C covers A93 only.

\thm{Theorem D.1}{Let $C_n=\binom{2n}{n}$ and put
\[
 H_n=\sum_{k=0}^n\frac{C_k}{16^k},\qquad
 R_n^*=\frac{H_n}{(2n+1)^2C_n}.
\]
For every $n\ge0$, with $x=2n+1$, we have
\[
 R_n^*\equiv 4^{-n}(25+21x+12x^2+24x^3)\pmod{27}. \tag{D.1}
\]
In particular, both assertions of A27 hold:
\[
 R_n^*\equiv\begin{cases}1&3\mid n,\\4&3\nmid n\end{cases}\pmod9,
 \qquad
 \frac{H_{(3^a-1)/2}}{3^{2a}}\equiv(-1)^a10\pmod{27}\quad(a\ge1).
\]}

\pf For $x\in\Z_3$ define
\[
 F(x)=\sum_{j\ge0}\binom{(x-1)/2}{j}\frac{(-3/4)^j}{2j+1}.
\]
The binomial coefficients are $3$-integral by continuity from nonnegative integers. Thus the valuations of the terms are at least $j-v_3(2j+1)$, which tends to infinity uniformly in $x$.

At $x=2n+1$ the sum terminates. Integrating the binomial expansion over the real unit interval gives the rational identity
\[
 I_n:=F(2n+1)=\int_0^1(1-3t^2/4)^n\,dt.
\]
Integrating the derivative of $t(1-3t^2/4)^n$ yields
$(2n+1)I_n-2nI_{n-1}=4^{-n}$ for $n\ge1$. Multiply by $C_n/4^n$ and use $2nC_n=4(2n-1)C_{n-1}$. The resulting recurrence telescopes from $I_0=1$ to give
\[
 H_n=(2n+1)C_n4^{-n}F(2n+1),\qquad R_n^*=4^{-n}\frac{F(x)}{x}. \tag{D.2}
\]

\pg
\noindent\textbf{The zero at the origin.}
Consider the series
\[
 A(z)=\sum_{j\ge0}\frac{C_j}{4^j(2j+1)}z^{2j+1},
 \qquad A'(z)=(1-z^2)^{-1/2}.
\]
In $\Q[[z]]$ we have $A(3z-4z^3)=3A(z)$. Indeed,
\[
 1-(3z-4z^3)^2=(1-z^2)(1-4z^2)^2,
\]
so the two derivatives agree when the square root with constant term $1$ is used. Both constant terms vanish. The identity holds throughout $|z|_3<1$: on each closed disc of radius $r<1$ the inner polynomial has norm at most $\max(r/3,r^3)<1$, so the composition converges uniformly.

Take $z=\sqrt3/2$ in $\Q_3(\sqrt3)$. Then $v_3(z)=1/2$ and $3z-4z^3=0$, hence $A(z)=0$. Since $\binom{-1/2}{j}=(-1)^jC_j/4^j$, we obtain
\[
 F(0)=\sum_{j\ge0}\frac{C_j}{2j+1}\left(\frac3{16}\right)^j
 =\frac{A(z)}z=0. \tag{D.3}
\]

\medskip\noindent\textbf{Division before truncation.}
For $x\ne0$ put $G(x)=(F(x)-F(0))/x$. Vandermonde's identity gives
\[
 D_j(x):=\frac{\binom{(x-1)/2}{j}-\binom{-1/2}{j}}x
 =\sum_{r=1}^j\frac1{2r}\binom{-1/2}{j-r}\binom{x/2-1}{r-1}.
\]
Only $2r$ can cost precision on the right. Consequently
\[
 v_3\left(\frac{(-3/4)^j}{2j+1}D_j(x)\right)
 \ge j-v_3(2j+1)-\lfloor\log_3 j\rfloor .
\]
For $j=5,6,7,8$ the lower bounds are $4,5,5,7$. For $j\ge9$, put $s=\lfloor\log_3 j\rfloor$. Since $2j+1<3^{s+2}$, the bound is at least $3^s-2s-1\ge4$. Thus even when $3$ divides $x$, four terms suffice:
\[
 G(x)\equiv\sum_{j=1}^4\frac{(-3/4)^j}{2j+1}D_j(x)\pmod{27}.
\]
Expanding the finite sum over $\Q$ gives
\[
 -\frac{16217}{71680}+\frac{19059}{573440}x-\frac{39}{14336}x^2+\frac3{32768}x^3.
\]
All four denominators are units. Reduction gives $25+21x+12x^2+24x^3$ modulo $27$, proving (D.1) by (D.2) and (D.3).

\pg
\noindent\textbf{The two residues.}
Since $x^3\equiv x\pmod3$ and $4^{-n}\equiv1-3n\pmod9$, (D.1) gives
\[
 R_n^*\equiv(1-3n)(7+3(2n+1)^2)\equiv1+3n^2\pmod9.
\]
This gives the first assertion. It also shows that $v_3(H_n)=2v_3(2n+1)+v_3(C_n)$.

\medskip\noindent\textbf{The indices $2n+1=3^a$.}
Put $n_a=(3^a-1)/2$ and $B_a=4^{-n_a}C_{n_a}$. Then
\[
 3^{-2a}H_{n_a}=B_aG(3^a),\qquad G(3^a)\equiv25\pmod{27}\quad(a\ge2).
\]
In $C_{n_a}=(-1)^{n_a}\prod_{k=1}^{n_a}(1-3^a/k)$, separate the multiples of $3$. Since $\lfloor n_a/3\rfloor=n_{a-1}$ and $n_a-n_{a-1}=3^{a-1}$ is odd, we get
\[
 B_a=-B_{a-1}4^{-3^{a-1}}
 \prod_{\substack{1\le k\le n_a\\3\nmid k}}\left(1-\frac{3^a}{k}\right).
\]
For $a\ge3$ every factor in the product is $1$ modulo $27$, and $4^9\equiv1\pmod{27}$. Hence $B_a\equiv-B_{a-1}\pmod{27}$. As $B_2=70/256\equiv22\pmod{27}$, we obtain
\[
 3^{-2a}H_{n_a}\equiv(-1)^a22\cdot25\equiv(-1)^a10\pmod{27}\qquad(a\ge2).
\]
Finally $H_1/9=1/8\equiv-10\pmod{27}$, which covers $a=1$.\done

\submark{Declaration}
\section*{Declaration}
GPT-6.3 Astra was used in the preparation of this article. Claude Fable5.2 contributed to the development of the proof strategy.

\par\smallskip\noindent{\small Last modified: 2026-12-22 17:06:13 (UTC+08:00)}\par

\submark{References}

\end{document}